%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\input{metadata}
\input{preamble}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  \input{abstract}
\end{abstract}

\input{manuscript}
\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}

%% file: metadata.tex
\newcommand{\PaperTitle}{One more live variable gives a nearly linear refutation}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

%% file: preamble.tex
\usepackage{amsmath}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifdefined\ArchiveEdition
  \tagpdfsetup{
    role/new-attribute={aria-banner}{/O /Layout /Placement /Block},
    role/new-attribute={itemize}{/O /List /ListNumbering /Disc},
    role/new-attribute={enumerate}{/O /List /ListNumbering /None}
  }

\fi

%% file: abstract.tex
How much time can a resolution proof save if it may keep one more
variable in memory? We construct formulas on which the shortest
refutation takes doubly exponentially many steps at the minimum
variable space $k$, and only $\Theta(k\log k)$ steps at $k+1$.
Space counts distinct variables among the clauses currently held.
The fast proof takes linear time in the number of clauses, and every
proof must read every clause. Each clause has at most three literals
and each variable occurs at most three times.

Where does the slow proof spend its time? In every such proof
a constant fraction of the clauses must each be read doubly
exponentially often. One fixed fast proof reads all those clauses
once each, even if different slow proofs struggle with different
clauses. In fact every slow proof has doubly exponentially many
disjoint time intervals, each reading a constant fraction of the
input. Even a cache for a sufficiently small constant fraction
of the clauses cannot remove the delay in fetching them.
The fast proof has its own limitation. In every proof at $k+1$
some time cut separates two reads of each of $\Omega(k)$
different implications.

We can also prescribe the last slow budget anywhere from $k$ to
$\alpha k$ for any fixed $1<\alpha<3/2$. The construction separates
two tasks. A small formula makes a long computation unavoidable at
low space. A second computation sets the exact price of a shortcut.
Local tests make each clause of the first computation indispensable
even when the proof takes the shortcut.

%% file: manuscript.tex
\section{How much is the next variable worth?}

Suppose that the clauses on a proof writer's desk mention at most
$k$ different variables. The writer can keep many facts about those
variables. To bring in a new one at a full desk, the writer must
first clear every clause mentioning some old variable. A fact that
took a long time to establish can disappear in that single decision.

There is an easy way to give the writer a shortcut. Put two
contradictions on disjoint variables. Make one slow but possible at
$k$, and the other quick but impossible until $k+1$. This explains
how an abrupt change might arise. It also leaves the writer free to
ignore half the problem.

What if deleting \emph{any} input clause makes the formula satisfiable?
Now the fast proof has to read everything the slow proof reads.
Our construction exploits the difference between reading a clause
and doing the computation it describes. To unlock the shortcut the
writer uses each clause to rule out a local exception. All these
tests together take just one linear pass up to a constant factor.
At the smaller budget the writer can run the same tests, but cannot
afford to use what they unlock.

\input{sections/claim}

\subsection{Where the comparison is tight}

Razborov's Theorem~3.3~\cite{raz} already gives doubly exponential
length in variable space and protects a much wider range of budgets,
even against semantic proofs. We ask instead where the hard range
\emph{ends}. On the very next integer budget our upper bound meets
the cost of reading the input. It still exceeds the minimum space
by a logarithmic factor when we measure time as a function of $k$.

Two other comparisons depend on the unit of memory.
Nordstr\"om and H{\aa}stad~\cite[Theorem~7]{nh} combine two
contradictions to get a linear proof with constant extra space.
Their variable space counts literal occurrences
\cite[Section~1.1]{nh}. Our charge is the size of the support,
as distinguished in Definitions~2.2 and~2.3 of~\cite{bn}.
Ben-Sasson and Nordstr\"om~\cite[Theorem~E.5]{bn} already combine
minimal inputs and linear fast proofs with a clause-space tradeoff.
Here we require the precise change in the number of distinct live
variables as well as small width, bounded occurrence and minimality.
The two routes through the proof remain different.

Hertel~\cite[Section~6.2]{hertel} already relates variable space
to pebbling without sliding. Our graph realizes the same exact
price for visits with guesses and for a single forward pass.

The schedule lemma uses the game of Galesi, Talebanfard and Tor\'an~\cite{gtt}. The main construction
uses expansion~\cite{hlw}, additive polynomial evaluation~\cite{lch},
sorting networks~\cite{batcher} and the pebbling and routing results
collected in~\cite{peb}. We give the two components separately so
that a reader can first check the space accounting at the join.

\input{sections/proof}

\section*{AI assistance}
AI tools contributed to the choice of constructions, proof search,
drafting and critical review. The proofs have not been formally verified.

%% file: sections/claim.tex
\begin{statementblock}{Theorem}{thresholds}{Two exact thresholds}

Fix \(1<\alpha<3/2\). For all sufficiently large integers \(u\) and every integer \(u\le v\le\alpha u\), one can construct in polynomial time a minimally unsatisfiable CNF \(F\) of \(M=\Theta(u\log u)\) clauses with width and occurrence at most three. Its minimum variable space is \(u\). The least number of steps at cap \(j\) satisfies

\[ T_j(F)=
 \begin{cases}
 \infty & j<u,\\
 2^{2^{\Theta(u)}} & u\le j\le v,\\
 \Theta(M)& j\ge v+1 .
 \end{cases}\]

The constants are uniform for fixed \(\alpha\). Taking \(u=v=k\) gives the one-variable jump. Every proof has to download all \(M\) clauses, so the fast time has the best possible order on this input.

\end{statementblock}

We can impose a further condition on the same formulas. Imagine highlighting all clauses read exactly once by one fixed fast proof. Every slow proof must download \(\Omega(M)\) highlighted clauses \(2^{2^{\Omega(u)}}\) times \textbf{each}. It may choose different expensive clauses. In fact there are \(2^{2^{\Omega(u)}}\) disjoint time intervals each reading \(\Omega(M)\) distinct highlighted clauses. The fast proof makes only constantly many reads per clause even outside the highlighted set. Yet at \(v+1\) no proof can read everything just once. At some time cut \(\Omega(u)\) distinct implications must be downloaded on both sides.

\textbf{Reading guide.} The first part combines two independent constructions. The next parts supply them. The slow computation chooses one mask for an entire trace. The fast computation uses paths chosen afresh for each pair of times. Neither choice requires an algorithm to find it.

%% file: sections/proof.tex
\section{What does a variable buy?}\label{sec:1}

A step downloads one input clause, erases one held clause or resolves \(A\vee x\) and \(B\vee\neg x\) to \(A\vee B\). Parents remain until erased. Start empty and derive the empty clause. Count distinct variables in all held clauses, including at downloads. Write \(V\) for minimum space and take impossible minima as infinity. Time counts steps, irrespective of their bit cost.

Consider \(a,\ \neg a\vee x,\ \neg x\vee b,\ \neg b\). Looking at \(\{a,x\}\) forces \(x=1\). Looking at \(\{x,b\}\) forces \(x=0\). Keeping \(x\) between inspections gives a contradiction. Forget it in between and both inspections can pass.

A \textbf{schedule} lists sets of variables called bags. A trace assigns each bag values satisfying every input clause supported in it. Values agree on consecutive intersections. Let \(s_j\) be the minimum number of bags without a trace at cap \(j\).

\begin{statementblock}{Lemma}{schedule}{Schedule}

For \(j\ge1\), \(s_j\le T_j\le s_j2^{O(j)}\).

\end{statementblock}

\begin{namedproof}{Lemma}{schedule}{Proof}

Take the live sets immediately after downloads. Between downloads no new variable enters. A trace would keep every held clause true by induction. Conversely, maintain a CNF for the reachable assignments. To forget a variable add all nontautological resolvents on it, then erase every clause mentioning it. This projects exactly since incompatible demands on that variable violate a resolvent. Download the next bag\textquotesingle s requirements. When no assignment remains eliminate all remaining variables. There are at most \(3^j\) distinct clauses per bag. Even testing all pairs at each elimination gives the bound.\end{namedproof}

On \(n\) variables a shortest traceless schedule never repeats its bag and its set of reachable assignments together. One could delete the intervening steps. Hence finite \(s_j\) is at most \(2^{n+2^j}\). This will bound the slow times from above once we know feasibility.

\subsection{Two ingredients}\label{two-ingredients}

A \textbf{track} starts with a positive unit. A meeting of two tracks with current names \(x,y\) adds the rules

\[ x\land y\to z,\quad z\land y\to w\]

and replaces their names by fresh \(z,w\). Each update retires one parent permanently, so no unordered parent pair repeats. Each name participates in constantly many rules.

\begin{itemize}
\tightlist
\item
  \textbf{Control lemma.} On \(q\) tracks one can schedule \(\Theta(q\log q)\) meetings and deny a final head so that the formula \(P_q\) has \(V(P_q)=q+1\). The upper bound is immediate. From the current units derive \(z\), erase \(x\), derive \(w\), erase \(y\).
\item
  \textbf{Delay lemma.} For \(u,v\) in the theorem there is a ternary contradiction \(G\) with \(O(v\log v)\) clauses, \(V(G)\le u-100\) and \(s_v(G)\ge 2^{2^{\Omega(v)}}\). Ternary means width at most three. There is no occurrence requirement here.
\end{itemize}

Both constructions are deterministic and polynomial time. Using the control twice turns the slack of 100 into an exact threshold.

\section{A switch that keeps every clause necessary}\label{sec:2}

\subsection{Two exact prices in one formula}\label{two-exact-prices-in-one-formula}

Allow \textbf{any} ternary \(G\) with \(m\) nonempty clauses. It may be satisfiable, use a variable arbitrarily often or use it in only one polarity. For any sufficiently large \(u\le v\), without a ratio restriction, put \(f(t)=\min(v+1,\max(u,t))\). We construct a minimal contradiction \(F\) of width and occurrence at most three with

\[ \begin{aligned}
 M&=\Theta(m+v\log v), & T_{v+1}(F)&=\Theta(M),\\
 f(V(G))&\le V(F)\le f(V(G)+7), &
 s_j(F)&\ge s_j(G) \quad (j\le v).
 \end{aligned}\]

Putting two contradictions side by side would let a proof ignore one entirely. Instead every clause gets to veto activation itself.

\subsection{Building the formula}\label{building-the-formula}

Use switches \(a,b\). In the main computation \(P_v\), replace each source \(x\) by \(a\to x\) and the output denial by \(b\to\neg z\). For each clause of \(G\) repeat literals to fill three slots and use fresh selectors

\[ p_1\vee p_2\vee p_3,\qquad
 p_i\land h_i\to\ell_i,\quad (h_1,h_2,h_3)=(a,b,a).\]

Call these and the switched computation, including its rules, the main clauses. If either switch is off, select a slot at an off switch in each group. Set all tracks to zero if \(a=0\) and to one otherwise.

For each main clause \(C\) add a test bit \(t_C\) and the clauses \(t_C\to\neg\ell\) for \(\ell\in C\). Use a second computation \(P_{u-1}\) without its denial, retaining just its output \(d\) and its ancestors. For each \(h=a,b\) add a chain expressing

\[ \neg d\vee t_1\vee\cdots\vee t_s\vee h .\]

The two chains use the same test order. With \(r_0=d\), \(r_s=h\) use \(\neg r_{i-1}\vee t_i\vee r_i\), with the interior names private to the chain. Now \(d\) is forced. Each main clause rules out its own test, forcing both switches on, a contradiction.

\subsection{What if we delete one clause?}\label{what-if-we-delete-one-clause}

Removing a chain link permits just its switch off. Stop the chain there with every test false. For a missing preliminary source or rule set its head and descendants false, all other preliminary names true. This turns off \(d\) and permits both switches off.

For the other deletions turn on just \(t_C\). Both chains can now end at either value. If \(C\) is missing, make every literal of \(C\) false. If one test implication is missing, make only its tested literal true. Here is why the other clauses permit that choice.

\begin{itemize}
\tightlist
\item
  For an update turn both switches off. Set only the two parents true to falsify the update. No other rule has this pair. To spare a parent literal set only the other parent true. To spare the head literal set all track bits true.
\item
  For a source set \(b=0\) and every other main track bit true. For the denial set \(a=0\) and every other main track bit false. Choose the two remaining bits of the clause as required.
\item
  For the selector disjunction disable both switches. For a selector implication leave the other switch off. Choose its selector, switch and literal as required. If the selector must be false, select a sibling at the other switch. Otherwise it alone suffices. Every other group can still select a disabled slot.
\end{itemize}

\subsection{Splitting names without paying for every walk}\label{splitting-names-without-paying-for-every-walk}

Replace each variable by a directed path of copies, one per occurrence, positive occurrences first. Include an implication on each edge. Use the last positive copy as representative. Both signs occur since a one-sided variable could satisfy all its clauses in a minimal contradiction. Equal copies lift assignments. A true positive or a false negative copy has the same value at the representative, so the new formula is inconsistent.

For an old clause deletion use equal copies. For a missing path edge within the positives or just after them, take a deletion witness for a clause with a positive occurrence upstream. Its variable is false. Set the whole upstream segment true. This repairs the clause without hurting another. For a cut within the negatives reverse the argument using a downstream negative occurrence. Thus minimality survives. Each name has one original occurrence and at most two path edges.

To derive \(\neg t_C\), resolve \(C\) against its opposite test literals. On a bounded path move a positive literal forward or a negative one backward to the representative. On a long path doing that for each test separately could cost quadratic time.

Instead group all selector implications by the variable of \(G\) they use, then list all remaining main clauses. Each switch and each original variable has one opposite pair of occurrences per relevant test. Number its pairs in encounter order. For a list of length \(l\) use

\[ U_l\to\cdots\to U_1\to U_0\to W_1\to\cdots\to W_l\]

where \(U_0\) is the extra chain output for a switch. Omit it for an original variable. From \(U_i\to W_i\) derive \(U_{i+1}\to W_{i+1}\) by two resolutions. The first pair costs at most two links. Whether the positive occurrence is in \(C\) or its test, move it to the negative one with the current implication. Keep one implication per switch and one for the current original variable. These three suffice even if the signs alternate. All other paths have bounded length. Resolving successive negative test units into the chain steps therefore costs linear time and constant space after obtaining \(d\). Run the same procedure afresh for the other chain.

\subsection{Two projections and two executions}\label{two-projections-and-two-executions}

Identify copies. Any substitution by literals and constants projects a bag to at most as many names. A trace of the image lifts pointwise, including on consecutive intersections.

First set switches, tests and interior chain bits false. Set main tracks to zero, selectors to one. Only the preliminary computation with its denial remains. Pruning cannot decrease its price. Thus \(V(F)\ge u\). Second set both switches, both chains and preliminary names true, tests false, and substitute \(\ell_i\) for \(p_i\). This leaves \(G\) and \(P_v\) on disjoint names. Through cap \(v\) every projected schedule has a trace on \(P_v\). Hence any failure requires failure on \(G\). This proves the two lower bounds on space and schedule length.

Order negative copies on track paths by forward use, with auxiliary test uses last. A unit at a positive occurrence travels to its next negative use before the rule is downloaded. Erase the old copy as soon as its successor is derived. After an update erase the retiring parent. There is never more than one extra variable beyond the current heads. This also works in the pruned preliminary computation by dropping units after their last use.

At \(v+1\) obtain \(d\) and derive \(a\) by the first chain. Discard \(d\). Walk \(a\) along its path, producing the \(v\) source units in encounter order. With \(v-1\) already stored there is room for the last switch copy and either its successor or the new source. Run the main sweep, retaining only its output at the denial occurrence. Recompute \(d\) in the other \(v\) slots, possible even for \(u=v\). Derive \(b\), walk it to the denial and finish. Including erasures the time is \(O(M)\). Each main meeting and each selector group contributes distinct clauses, so \(M=\Theta(m+v\log v)\). Every one must be read.

For the other execution keep \(d\) until both switches are available, then keep just their representatives alongside a proof of \(G\). For a download reserve its original post-download names. Move the three positive selectors of its disjunction to their gate copies, requiring at most four selector names in transit. Download one gate and eliminate its selector immediately. This needs at most three selectors, two switch representatives, one raw switch copy and one raw literal copy beyond the reservation. Move the negative switch to its representative and eliminate it. At most two selectors remain when this walk needs two switch copies. Move the surviving literal to its representative. Repeat for the other slots and contract repetitions. Tautological axioms can be omitted by forwarding stronger subclauses. Thus seven extra names suffice. The two chains take constant space after the preliminary sweep, absorbed by \(u\). This proves the upper bound whenever \(V(G)\) is finite.

Apply the delay lemma. Then \(V(F)=u\), and all times through \(v\) from \(u\) have the claimed lower bound by monotonicity. The schedule lemma and \(n\le 3M\) give the matching order of the double exponent. This proves the theorem subject only to the two ingredients.

\subsection{Can the fast proof read everything just once?}\label{can-the-fast-proof-read-everything-just-once}

Even unlimited time cannot buy this saving on the sparse family. Fix \(\alpha<\gamma<3/2\). Use the delay lemma with last budget \(w=\lfloor\gamma u\rfloor\) and ratio bound \(\gamma\), keeping the actual control at \(v\). Use \(w\) also for sizing the delay squares. This changes only constants.

Give each path of copies of a data variable of \(G\) its own color. Give a selector path the color of its data literal. Ignore other paths. For a proof at space \(j\), let \(b\) be the maximum, over time cuts, of the number of colors for which \textbf{the same path implication} is downloaded on both sides. Then

\[                         j+b>w.\]

At \(v+1\) every proof must return to linearly many different paths across one cut. This is compatible with using each clause only constantly often.

\textbf{Which links must return?} Give each uninterrupted lifetime of a physical copy its own Boolean variable. Write one clause per actual download, using those variables. A satisfying assignment would keep all held clauses true by induction. Thus the list is inconsistent. Keep a minimal inconsistent sublist. It contains every printed clause at least once. Otherwise a deletion witness for the missing clause would satisfy it by assigning all lifetimes of each copy the same value.

Every lifetime used in this sublist occurs with both signs. A pure lifetime could satisfy all its clauses after we satisfied the rest. But a copy with a positive original occurrence occurs negatively \textbf{only} on its outgoing path link. A negative copy occurs positively only on its incoming link. Therefore if retained uses of a copy straddle a time at which it is absent, two separate lifetimes require the very same link, one on each side.

\textbf{Recover the hard input.} Fill each copy\textquotesingle s interval from its first to its last retained use. Merge all intervals of each color. The result is an interval. Indeed consecutive copies meet at a retained path link, and each selector meets its data bit at a retained gate. At every time at most \(j\) colors have a physical representative present. Each further color in the filled intervals has a missing copy with retained uses on both sides. The preceding argument charges it to a returning link of that color. Hence at most \(j+b\) colors are present.

Each retained selector disjunction brings together all colors of its original clause of \(G\). Keep one such bag per clause in time order. A trace would satisfy \(G\) because every color occupies an interval. This gives a traceless schedule with at most \(M\) bags, impossible at cap \(w\) by the delay lemma.

\subsection{What must the proof remember?}\label{what-must-the-proof-remember}

Could the writer repeatedly visit one small set of names and remember only simple facts about them? Fix any refutation at any slow cap. On a single bag, its held conjunctions realize \textbf{every binary labeling} of a set of exponentially many assignments. Even if we discard every conjunction that a small circuit predicts well on a second fixed set, all the labelings still occur. Both sets may depend on the proof.

In fact let a schedule carry any Boolean predicate per bag. Require the first bag\textquotesingle s local axioms to imply its predicate. At each transition, any assignment satisfying the old predicate, continued consistently on the intersection and satisfying the new local axioms, must satisfy the new predicate. Require the last predicate to be false. The conjunctions held immediately after downloads obey these rules. Resolution and erasure preserve every satisfying assignment through to the next download or to the contradiction.

Keep a shortest subsequence still obeying the rules. It is traceless, so has at least \(s_j\) entries. On a repeated bag no earlier predicate implies a later one, since we could keep the earlier entry and skip through the later one. Thus some bag carries at least \(s_j/2^n=2^{2^{\Omega(u)}}\) distinct predicates.

Say that a family shatters a set of assignments if it realizes every labeling there. If its largest shattered set has size \(d\), the family has at most \(\sum_{i=0}^d\binom{2^j}{i}\le (2^j+1)^d\) members. Indeed split the family on one entry and project it away. The union of the projections shatters at most \(d\) entries. Their intersection shatters at most \(d-1\), since we could add the split entry. Their sizes sum to the original size, so induction gives the binomial bound starting with one pattern on zero entries or at dimension zero. Thus we can shatter two disjoint sets together, each of size \(h=2^{\Omega(u)}\).

There is a single hard test for \textbf{all} the first labelings. Fix any \(L\) predictors on the second set before choosing its labels. For random independent fair labels, the chance that any predictor has agreement outside \(1/2\pm\epsilon\) is at most \(2L\exp(-2\epsilon^2h)\) by the fair-bit tail bound and a union bound. Whenever this is below one, fix one successful labeling. Shattering supplies a separate snapshot with these very same answers for each of the \(2^h\) possible first labelings.

For example take all circuits of \(r\) binary gates over a fixed finite basis, even allowing nondeterminism. Rename the at most \(2r+1\) relevant witness inputs. Listing gates, wires and output takes \(O((r+1)\log(j+r+2))\) bits. Thus for fixed \(\epsilon>0\) we may take \(r=\lfloor c\epsilon^2 h/\log h\rfloor\) for a small absolute \(c\). The same calculation allows \(r=\lfloor h^{1-\eta}\rfloor\) and \(\epsilon=h^{-\eta/4}\) for fixed \(0<\eta<1\).

What does this cost in actual clauses? Include as predictors all conjunctions with fewer than \(c' h/j\) \textbf{distinct wide clauses}, calling a clause wide if its width exceeds \(\rho j\). For small fixed \(\rho>0\) there are only \(\sum_{i\le\rho j}2^i\binom ji=o(h)\) narrow clauses, since \(\log h=\Omega(j)\). Record their presence by a bit vector and list each wide clause in \(O(j)\) bits. For small \(c'>0\) these predictors fit the same union bound at \(\epsilon=1/4\). Thus even after fixing the common test, doubly exponentially many snapshots each hold \(\Omega(h/j)\) distinct wide clauses together. The fast execution holds only \(O(u)\) clauses at once of constant width.

Only the length bound and bag count enter this argument. It gives neither an explicit hard function nor average hardness under the uniform distribution on the whole bag.

\section{Forcing a long computation with small clauses}\label{sec:3}

Write \(k=v\) throughout the delay construction. A schedule can retain a single bit for as long as it likes. If we print a fixed wire for each address bit of our counter, keeping that wire may obstruct every attempt to change the address. We will let the trace choose both the location of an entire check and the locations of its individual gates.

\subsection{What a short inspection cannot detect}\label{what-a-short-inspection-cannot-detect}

Consider a counter with \(2^p\) digits. A run of a finite automaton watches only one digit, numbered from zero. It chooses its address initially and accepts if it detects an error or an unfinished computation.

A binary command of length \(p\) specifies an index \(i\), most significant bit first. A run starts at any one address \(j\), with digit zero. For \(j<i\) demand one and replace by zero. For \(j=i\) demand zero and replace by one. Larger addresses keep their digit. Any failed demand sets a permanent accepting error. Accept also an incomplete last command or a final zero digit. A word is rejected precisely at a command boundary with no error at \textbf{any} address and all digits one. Until then the only error-free command at each complete step increments the binary counter at its least zero. The shortest rejection has length \(p(2^{2^p}-1)\).

The state stores the address in cyclic order, rotating one bit per letter, a one-hot phase of length \(p\), a three-way comparison of the prefixes, the digit and the error flag. Update the comparison before acting at the last phase. Reset the comparison on wrap. Check one-hot validity by accumulating a count saturated at two. Initial, accepting, equality and transition tests therefore all use \(O(p)\) bounded-input gates. Choose \(p=\Theta(k)\) below.

Encode words as a walk from \(P\) through \(S,C,T\) to \(Q\). For each letter \(a\) add a directed triangle \(C,U_a,V_a,C\). A record is a state, a pin \(*\) or an escape \(-\) or \(+\). Unused bit patterns decode to the pin. The two outer edges require only the pin at \(S,T\) respectively. On every other edge allow any pair with tail \(-\) or head \(+\). Otherwise \(S\to C\) goes from a pin to an initial state, \(C\to T\) from an accepting state to a pin, \(C\to U_a\) follows the transition and the two return edges copy a state.

A \textbf{vertex bag} holds at most two records and tests any edge present. The shortest schedule with no trace has \(4+3p(2^{2^p}-1)\) bags. Indeed, visit the edges spelling a shortest rejected word in order. A run starting at the pin cannot enter \(-\), and once in \(+\) cannot reach the last pin.

Conversely delete bags testing nothing and coalesce consecutive equal edges. A trace still extends by filling uninterrupted lifetimes. Disjoint consecutive edges start independent pieces. Within a piece the shared vertex at each boundary is all that needs to pass from one edge to the next. Equal consecutive boundary vertices coalesce. The resulting path has only the two outer tests as unary restrictions because each other relation projects onto both full domains by the escapes. A single edge is satisfiable. At direction changes choose \(-\) at sources and \(+\) at sinks unless pinned. Do the same at free endpoints. These choices satisfy every directed segment with a free end by propagating its escape. A segment pinned at both ends runs from \(S\) to \(T\) and, including its two pin tests, costs four edges plus three per letter. A shorter schedule therefore permits an accepting run on each such segment. The runs agree at pins.

\subsection{The budget for a change of record}\label{the-budget-for-a-change-of-record}

Choose fixed \(\lambda,\rho_0,\epsilon_0\) with

\[ 1/3<\lambda<1/(2\alpha),\quad 0<\rho_0<1,\quad
 3\rho_0\lambda>1,\quad (2+\epsilon_0)\lambda<1/\alpha,\quad
 \epsilon_0>0 .\]

Give each vertex \(W\sim\lambda k\) primary bits. Project a bag to that vertex when it holds more than \(\rho_0 W\) of them. At most two vertices can be present. In the forward direction we can afford both whole blocks and \(\epsilon_0 W\) working bits. All constants below are fixed independently of \(k\). Letters for local scales are reused only inside their constructions.

Place \(D\) virtual symbols at each of \(m\) rows, with \(m\) square. A symbol includes one digit modulo 101 per incident word edge and a packet symbol for the vertex record. We first describe how to choose which check must be active.

\textbf{Locating the test.} We construct a matrix \(M\) over \(F=\mathbb F_{101}\) with \(n=Dm\) columns, column sums zero, bounded row support, and the following property for \textbf{every} set \(J\) of at least \(n/10\) columns. There is a set \(G(J)\) of more than \(3m/4\) rows such that

\[ e_i-e_j \in \operatorname{span} M_J \quad (i,j\in G(J)).\]

Take a constant-degree symmetric walk on \(m\) vertices with all nonconstant absolute eigenvalues at most \(1/16\). For example, use the degree-eight modular shears and inverses of \href{https://www.ias.edu/sites/default/files/math/csdm/05-06/shoory_expander_graphs_and_their_applications.pdf\#page=69}{Hoory, Linial and Wigderson, Construction 8.1 and Theorem 8.2}, make the walk half lazy and raise to a constant power with \(((8+5\sqrt2)/16)^d\le1/16\). List all labeled walks of 80 vertices starting at every vertex. For each walk take all coefficient vectors in \(F^{80}\) of sum zero. One column is the indicated combination of the visited unit vectors. Repetitions are retained. Each row meets constantly many columns since all lengths and degrees are constant.

If a row labeling has no value on more than \(4m/5\) vertices, a random listed walk is monochromatic with probability at most \((4/5+1/16)^{79}\). Indeed the transition compressed to a class of fraction \(f\) has norm at most \(f+1/16\) by separating the constant projection. Multiply the resulting bound by \(f\) and sum over classes. On a nonmonochromatic walk the probability of a zero pairing is \(1/101\). The total is less than \(1/10\). Thus every vector orthogonal to the selected columns has some value on more than \(4m/5\) positions.

Partition rows by equality of their evaluations on this entire orthogonal space. Suppose the largest class has fraction at most \(3/4\). For a uniform vector of the space and a fixed row, the expected fraction of rows outside its class matching its value is at most \(1/101\), since each difference is a nonzero linear functional. Hence the probability that its value occupies more than \(4/5\) of all positions is at most \(20/101\) by Markov. Averaging over rows contradicts the fraction exceeding \(4/5\). The largest class gives \(G(J)\) by double orthogonality.

Use the \(m\) locator rows and their \(D\) symbol positions each. Call these positions virtual. Put the same number of physical positions at each row. Power the locator walk on rows further to give a separate symmetric walk of degree \(d\) and nonconstant absolute eigenvalues at most \(\sigma\), with \(\sigma^2<(1-\rho_0)/2000\). At each physical position store a separate contribution for every virtual position at every outgoing neighbor, including multiplicities. Sum the incoming contributions separately in each component of the virtual product alphabet. All alphabets, including this larger physical alphabet of size \(A_*\), are constant. Encode a physical position by the weight of its \(B\) bits modulo \(A_*\).

Take \(B>2A_* /(1-\rho_0)\). If at most \(\rho_0 W\) bits are held, the fraction of physical positions with at least \(A_*\) free bits exceeds \((1-\rho_0)/2\). Otherwise positions with fewer free bits alone would cost more than \(\rho_0 W\), since \((1-(1-\rho_0)/2)^2>\rho_0\). Hence a fraction \(x>(1-\rho_0)/2\) of rows has a free position. If a fraction \(y\) of rows has no incoming edge from these rows, the indicator mixing bound gives \(xy\le\sigma\sqrt{xy}\). Thus \(y<0.001\). Every virtual position on the remaining rows has an independent adjustable summand. We may change them all jointly while preserving all held physical bits.

With \(W=BDm\), put a private list of \(b_0\) bits called bins on each row of each word edge. For the two vectors of locator digits \(a_u,a_v\) the residual \(M(a_u+a_v)-e_1\) sums to \(-1\). At each row enumerate every pattern of \textbf{all} physical bits contributing to its support that violates the equation. Require each such pattern to force the OR of the row\textquotesingle s bins. This takes constant width for fixed \(B,b_0\).

When either endpoint is absent call the bag a change site. By the column property the absent endpoint can move a single defect from \(-e_i\) to \(-e_j\) within its set of more than \(3m/4\) rows without touching held bits. With all columns available every pair of rows is connected by the listed walks, so any initial defect is possible. Choose one defect row between consecutive sites from the intersection of their two sets, using all rows at a missing end. More than \(m/2\) choices remain. Each incident edge uses independent components of the symbols, so these changes and the data changes below are simultaneous.

At a change site set every bin and private verifier bit of this edge to zero. The failed row just before the change uses a free contribution because its coordinate can be changed. Its full pattern is therefore invisible. Choose the initial defect in the first site\textquotesingle s set if needed. Consecutive sites with no intervening edge visit work the same way. When both records are present we must turn on one bin of their chosen row. We postpone the choice of bin until we know which wires are held at either end.

\section{How one bank can serve many bins}\label{sec:4}

We will divide the bins of an edge into a constant number of banks. A true bin forces its bank to check the edge. The difficulty is to keep the bank usable even if the proof has chosen in advance which private wires must stay zero. We first solve this problem on a small scale. Then we connect many such checks, moving a whole group at once so that addressing each bit separately does not cost a second logarithm.

\subsection{A packet that can change under a partial observation}\label{a-packet-that-can-change-under-a-partial-observation}

Use a fixed alphabet \(A\) of size \(2^{256}\) with field arithmetic. For an integer \(h\) put \(Q=|A|^h\), \(l=128h\) and \(t=\lceil\sqrt{lQ}\rceil^2\). A packet uses \(t\) positions of this alphabet. It has a payload of \(\Theta(t)\) bits and the following properties for some absolute \(\delta>0\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every payload is possible. Valid packets with different payloads differ in at least \(\delta t\) positions.
\item
  Starting with any valid packet, changing any specified twentieth of the positions suffices to realize any payload.
\item
  A proposed packet and its payload have a verification circuit of \(t\log^{O(1)}t\) bounded fan-in gates with locally computable wiring.
\end{enumerate}

Here are the details. For an inner word \(u\) of length \(l\) require \(Hu=0\) and read \(Ju\) as one symbol of the extension field of size \(Q\). Both matrices have \(h\) rows over \(A\). Choose their vertical stack Toeplitz so that \(\ker H\) has minimum distance greater than \(l/1024\) and any \(\lceil l/40\rceil\) columns of the stack span. For a uniform Toeplitz matrix the product against any fixed nonzero vector on either side is uniform. Expose diagonals successively using an extreme nonzero coordinate as pivot. The union bound for the two failures is at most

\[ 2^l |A|^{l/1024-h}+ |A|^{2h}2^l |A|^{-l/40}
 =2^{-3l/4}+2^{-7l/5}<1.\]

For the second term choose a nonzero row combination and a set of zeros. Seeds and test vectors can all be enumerated in \(\exp(O(h))\) time. Thus any fortieth of an inner word suffices to change its symbol while preserving validity.

Use \(Q\) such symbols as evaluations at the entire extension field of a polynomial of degree below \(Q-Q/128\). The remaining positions are unused. Read its highest \(Q/128\) permitted coefficients in the monic graded basis below. The root bound gives distance at least \((Q/128)(l/1024)\) in physical symbols. A twentieth of all positions, even after discarding the padding, frees at least \(Q/64\) inner words for large \(h\). Indeed with fewer, the free fraction would be at most \(1/64+1/40+o(1)\). Fix the high coefficients. The remaining \(Q-Q/64\) coefficients interpolate the unchanged symbols since the corresponding basis spans all lower degrees. Change the freed words to realize these evaluations.

For completeness use the \href{https://arxiv.org/abs/1404.3458}{additive transform of Lin, Chung and Han} in the following form. Let \(V_j\) be the span of the first \(j\) binary basis vectors in the extension field. The polynomials \(S_j(X)=\prod_{a\in V_j}(X-a)\) are additive by induction from \(S_0=X\) and \(S_{j+1}=S_j^2+S_j(e_{j+1})S_j\), where \(e_{j+1}\) is the next vector. Take products of the \(S_j\) according to the binary digits of the degree. In a recursive call on a coset of \(V_{j+1}\) split \(f=g+S_j h_1\). On either half \(S_j\) is constant, so combine corresponding coefficients and recurse. Guess the coefficients, evaluate and compare. This takes \(O(Q\log Q)\) field operations. Each has a Boolean circuit of size polynomial in \(\log t\), using polynomial basis arithmetic with an irreducible modulus found by enumeration. The transform uses only the level, coset prefix and coefficient index to locate neighbors and compute constants by binary linearity. The inner matrices have only \(O(\log^2 t)\) entries. Thus a gate\textquotesingle s type and neighbors can be computed from its index by circuits of size \(\log^{O(1)}t\). This last property will matter when we move gates.

\subsection{Routing around forbidden wires}\label{routing-around-forbidden-wires}

We need a bounded-width Boolean constraint system that can connect any matching of \(s\) senders to \(s\) receivers, passing packets of \(O(\log s)\) bits unchanged. A terminal is either unused or carries one packet. The system costs \(s\log^{O(1)}s\) bits and clauses. After forbidding \(f\) internal bits, discard at most \(200f\) terminals in total. Every matching on the rest can be realized with zeros at the forbidden bits and at all unused terminals. With no traffic all internal bits may be zero.

Use the symmetric constant-degree walk used for the locator on a square number \(N=\Theta(s)\) of vertices, at least \(2s\), with nonconstant absolute eigenvalues at most \(1/16\). Place each terminal at a different vertex. Give each directed edge \(O(\log N)\) lanes. At a vertex use a partial matching from arriving lanes and an optional sender to departing lanes and an optional receiver. Use one bit per crosspoint. Each active port has exactly one selected incident crosspoint, inactive ports have none, and a chosen pair has equal payloads. Binary running sums capped at two check the degrees. Use zero for unused port data and all counters of unused ports. Each lane shares its activity and data between its ends. These bounded-width tests have the asserted size. Tracing a sender gives a receiver of the same packet. It cannot enter a cycle since that would give an arrival two predecessors. Disjoint circulating traffic cannot create a false delivery.

\textbf{Delete faults, then repair expansion.} Delete both endpoints of a forbidden lane bit and the owner of any forbidden local bit. Write \(d\le2f\) for the number deleted. For \(d>N/100\) we may instead discard all terminals at cost \(100d\) (use the uniform bound \(200f\) below). Otherwise repeatedly remove any set of at most half the current vertices whose remaining boundary has weight below \(1/16\) times its size, with edge weights given by the original transition probabilities. The additional removed set \(R\) has size at most \(6d\). Indeed after one more removal it would still have size at most \((N+6d)/2<3N/4\) by induction. The spectral bound applied to its indicator gives original cut at least \(15|R|/64\), whereas the chronological cuts give at most \(d+|R|/16\). This proves the induction.

\textbf{Route all requests together.} Replace missing edges by loops, then make the walk half lazy. On the remaining \(n'\) vertices its symmetric kernel \(P\) has conductance \(\phi\ge1/32\). For a nonnegative \(g\) supported on at most half these vertices, integration over level sets and Cauchy-Schwarz give

\[ 2\phi\sum g_i^2\le\sum_{ij}P_{ij}|g_i^2-g_j^2|
 \le \sqrt{8\langle g,(I-P)g\rangle\sum g_i^2}.\]

Apply this to the two parts about a median. Their energies sum to at most the original energy and their squared norms sum to at least the sum of squared deviations from the mean. Thus the spectral gap is at least \(\phi^2/2\). Laziness gives nonnegative spectrum. For an even \(L=O(\log N)\) large enough all entries of \(P^j\) for \(j\ge L/2\) are between \(1/(2n')\) and \(3/(2n')\).

For each request independently sample an \(L\)-step walk conditioned on its two endpoints. In the first half the probability of being at \(v\) at step \(j\) is at most \(3P^j(u,v)\) from start \(u\). Summing over distinct starts costs at most three. Reverse the walk in the second half and use distinct ends. The number \(Z_v\) of paths visiting \(v\) has \(\mathbb E[2^{Z_v}]\le e^{3(L+1)}\) by independence. A union bound permits \(O(\log N)\) visits by distinct paths everywhere. Erase loops and assign a different lane to each use of a directed edge. This is an existence proof for the trace. The formula prints just the fixed network.

\subsection{Let gates choose their locations}\label{let-gates-choose-their-locations}

Consider a local check on a constant number of stored packets. The check may guess a complete valid word per packet, mismatching at most \(\tau=\lfloor\delta t/4\rfloor\) physical positions each. It reads payloads and tests a relation. Two checks seeing the same physical packet must use the same payload by the distance bound, even on a malformed physical packet.

Suppose the check, including validity and counting the omissions, has \(S=t\log^{O(1)}t\) sites with bounded degree and neighborhoods computable by \(\log^{O(1)}t\)-size circuits on site indices. Pad to \(S\ge10t\). A site can be a gate, a claimed input, a port reading a physical symbol, or a free choice. Use one logical read per physical symbol. An omission skips that read and is counted by an ordinary binary adder tree. Give the sites a second set of edges forming a chain in index order.

Print \(S+\lfloor S/2\rfloor\) interchangeable physical slots. Each active slot declares its index, local values and the packets on its incident ports. It checks the prescribed gate, neighbors and port activity from its index. Replicate the index computation per slot, using fixed-width gates guarded by activity so that every internal bit may be zero when inactive. Force every unused slot\textquotesingle s ports off. Directed connections use the routers above. One can use one router per pair of port numbers, with both indices and the transmitted value checked at both ends. Use a separate router for chain edges including entry from one of \(t\) external root bits. A true root must send, a false one cannot. Every active slot has a chain predecessor, from a root exactly for index one, and sends to the next index unless last. Unused ports are inactive.

Every true root forces a whole chain. Two such chains could not merge and would need \(2S\) slots. Every active slot traces back to a root by decreasing index. Hence a true root forces one copy of every site, with all its logical wires correct. For a physical read route a packet to a fixed terminal labeled by its position. There check the requested index and the value against the stored symbol. A logical read sends exactly when its omission bit is zero. An omitted read still counts in the omission sum. A disabled terminal has no active receiver. Primary symbols can be checked by a constant truth table on their physical bits, guarded by receipt. There is no shared private wire between the different fixed terminals.

Here and below take the router loss bound to be \(200f\). A forbidden bit in a slot or fixed terminal can disable that whole slot or terminal. A deleted router port disables its owning slot or terminal. Local root ports count as terminals, with their external root bits handled separately. Use disjoint internal bits, linking ports to owners by constraints. Thus \(f\) forbidden bits cost at most \(201f\) lost slots and terminals in total. With \(f\le\epsilon t\) for a sufficiently small constant \(\epsilon\), the remaining slots fit all \(S\) sites. Any surviving root can start their chain. Connect the required matchings, skipping reads at lost terminals. If at most \(f\) additional stored symbols per packet have been damaged, skip those too. Take \(203\epsilon<\delta/4\) so all these omissions fit. Assign zero to everything disabled. The zero choice works also when all roots are off, regardless of the stored data.

\section{Reading a record on a damaged array}\label{sec:5}

\subsection{A short certificate for a dense linear map}\label{a-short-certificate-for-a-dense-linear-map}

We need a map with many outputs and with no sparse nonzero linear combination of them. Printing its matrix would dominate the cost. Use a bipartite code on two copies of a square set of \(m_0\) roots. Join the copies by the symmetric walk of nonconstant norm at most \(1/16\), retaining parallel edges. Repeat all edges a fixed number of times to make degree \(l\ge 8\) divisible by four. Use a fixed field with more than \(l\) elements. Require the \(l\) incident values at each vertex to be evaluations at distinct points of a polynomial of degree below \(3l/4\). This gives a bounded-degree check matrix \(H\) on \(lm_0\) coordinates and code dimension \(t\ge lm_0/2\), since each side imposes at most \(lm_0/4\) checks.

For a nonzero codeword let \(x,y\) be the fractions of occupied vertices on the two sides and \(z\) the fraction of nonzero edges. An occupied vertex has at least \(l/4\) nonzero edges by the root bound. Thus for \(u=\max(x,y)>0\),

\[ u/4\le z\le xy+\sqrt{xy}/16\le u^2+u/16.\]

The middle bound follows by taking the inner product of the two indicators through the walk, splitting off constants. Hence \(u\ge3/16\), \(z\ge3/64\) and \(x\ge z\).

Give each root a digit for every edge whose left end lies in its one-step neighborhood. Let \(b_e\) sum the digits assigned to edge \(e\). The multiplicities on both sides are bounded. If a fraction \(v>0\) of roots cannot reach an occupied left vertex, then \(vx\le\sqrt{vx}/16\), hence \(v\le1/12\). Compute a systematic row basis \(G\) of this kernel with information positions \(I\) by elimination. Thus every nonzero combination of the rows of the map from root digits to \(Gb\) sees over nine tenths of the roots. Write \(H_G\) for the check matrix. Verify \(y=Gb\) by guessing \(w\) with \(b-\operatorname{embed}_I(y)=H_G^\top w\). Indeed the kernel of \(G\) is the row space of \(H_G\) and \(G\) is identity on \(I\). Each equation has bounded support.

\subsection{Spending one logarithm on the slow input}\label{spending-one-logarithm-on-the-slow-input}

\textbf{The record.} Write \(s\) for the number of groups and \(L\) for a large fixed power of \(\lceil\log_2 k\rceil\). Each group stores \(L\) digits of a fixed field \(F\) in one packet of length \(t=\Theta(L)\) as above, choosing the fixed multiplier large enough. Here the payload bits map onto the digits. Write \(x\) for the resulting \(s\)-row array. In addition hold one mask \(a\) of \(s\) field elements in a separate array of packets, one packet per element, with unused payload fixed. The same mask can serve the whole graph. The checks below use a mask packet of the same physical length as a data packet. Both arrays must satisfy

\[ Hx=0,\quad Ha=0 .\]

Use the bipartite check of the sparse readout on \(s\) edges for \(H\), now with local polynomial rate \(15/16\), degree divisible by 16 and nonconstant walk norm below \(1/64\). Then \(\operatorname{rank}H\le s/8\). Any nonzero column word differs from zero on at least \(d_0s\) edges, \(d_0=(1/16-1/64)/16\). Indeed if the larger occupied vertex fraction on either side is \(u>0\), the nonzero edge fraction lies between \(u/16\) and \(u^2+u/64\). Parallel edges have distinct local evaluation points.

A complete check may omit \(\eta s\) groups per array, where \(2\eta<d_0\). Within each remaining group allow the packet omissions. Two checks on unchanged storage agree first on every commonly read group by packet distance and then everywhere by \(d_0\). This works even if the storage itself is malformed.

\textbf{Let the trace choose the mask.} Take the sparse readout \(Gb\) on \(m_0\) root vertices with \(m_0\) square, using one bundle of data digits per root. Denote its original check by \(H_G\) and its full information set by \(I\), of size \(r=\Theta(m_0)\). Each root contributes a constant number \(d\) of digits to the edge sums \(b\). Precompose this contribution with a \(d\) by \(D_0\) Vandermonde matrix on distinct field points, \(D_0\ge20d\). Set \(s=D_0m_0\) and take \(D_0\) large enough that \(r\le s/10\). Choose \(F\) large enough for all these fixed degrees. Call the resulting map from \(s\) inputs to \(r\) outputs \(P\). Every nonzero combination of output rows sees more than \(90\%\) of roots by the sparse readout estimate. At each of those roots it loses at most \(d-1\) coordinates by the polynomial root bound. Its support thus exceeds \(0.8s\).

The record is read from

\[ y=P\operatorname{diag}(a)x .\]

Every allowed mask gives a single answer. Only when constructing a trace must we be able to \textbf{change} the answer. There exists one allowed mask for which changes on any \(0.99s\) or more rows of any valid \(x\) can prescribe all of \(y\) while preserving \(Hx=0\).

Indeed a failure on a set \(U\) of those rows gives a nonzero row combination \(u\) of \(P\) and a row \(v\) in the row space of \(H\) with \(a_i u_i=v_i\) on \(U\). This is the annihilator of the kernel of \(H\) restricted to columns in \(U\). For fixed \(U,u,v\) an unrestricted uniform mask satisfies these equalities with probability at most \(|F|^{-0.79s}\). Conditioning on \(Ha=0\) costs at most \(|F|^{s/8}\). The union bound is at most

\[ 2^s |F|^{s/10+s/8+s/8-0.79s}<1.\]

The same mask works separately on every lane. No search for it is part of constructing the formula.

Use the physical spreading above, powering the walk so the fraction of unreachable virtual symbols is below \(0.001\). At absence, more than \(0.99s\) groups have a twentieth of their positions free, by counting unavailable symbols. Reset only those packets. The locator digits remain independently adjustable. Once a vertex is absent, prepare the next required record in advance, preserving held bits. Start with valid packets encoding the first requested record and never change the data while present.

\textbf{What a bank checks.} Use \(S=O(s)\) logical sites of bounded degree with \(O(L)\) bits per port. One chain through all sites checks the following operations.

\begin{itemize}
\tightlist
\item
  Read the two endpoint arrays and the mask, checking omissions by running counts starting at zero, without overflow. Check \(H\), masking, the Vandermonde sums and \(b-\operatorname{embed}_I(y)=H_G^\top w\) lane by lane. Each equation uses constantly many neighboring vectors.
\item
  In edge order take one strip for every member of \(I\). Use two ranges of \(\lfloor(L-1)/2\rfloor\) lanes per strip for address and phase, mapping each digit onto a bit. Thus \(p=r\lfloor(L-1)/2\rfloor\). Reserve a fixed number of extra lanes instead of one if needed for the finite state, adjusting \(p\) accordingly. Read those fields on the first information strip. Use the counter tests, passing the boundary digit, rotation wrap, finite state and summaries unchanged across skipped strips. A strip counts phase ones up to two and checks adjacent shifts, equality, boundary digits and the comparison with the next letter. Combine counts by saturated addition and truth flags by conjunction. Pass global fields by copies. Off \(I\) use zero for the embedded vector.
\item
  Certify the \(O(s)\) fixed bits marking \(I\) and its first strip. They can be computed by elimination but need not have simple index formulas. Pack them as coefficients in the graded basis above over a binary field of size \(Q=\Theta(s/\log s)\), with degree below \(Q/4\) by choice of constant. Verify all evaluations by the additive transform in \(O(Q\log Q)=O(s)\) sites. Compare each to the printed value at \(\Theta(\log s)\) distinct fixed terminals, using equal repetition counts and chains for copying. Count omissions here too, allowing a tenth of these terminals. The root bound fixes all coefficients. Distribute their bits in regular order at \(O(\log s)\) sites per coefficient.
\end{itemize}

The remaining incidences are given by field operations, labeled modular shear walks, fixed groupings, strips and transform indices. Each neighbor and gate description takes polynomial in \(\log s\) arithmetic on bits, including the transform constants by the subspace recurrence. Use rectangular arrays, binary arithmetic and binary copy trees. Choose the exponent of \(L\) larger than the fixed circuit exponents for this indexing. Per site this leaves \(O(L\log^{O(1)} L)\) gates with gate neighbors computable in \(\log^{O(1)} L\) gates: vector operations repeat the same circuit per lane, and the index arithmetic itself uses regularly wired schoolbook operations. Fixed parameters such as a modulus are local constants. No arbitrary table of \(s\) addresses is assumed.

\subsection{Carrying a group through a damaged bank}\label{carrying-a-group-through-a-damaged-bank}

As in the local verifier, use \(S+\lfloor S/2\rfloor\) movable slots, fixed read terminals and a chain entering from a start terminal. A start terminal serves \(\Theta(L)\) bare bins. Use a separate router per pair of port numbers, including chain and physical requests. An active slot accepts exactly one chain predecessor across all routers together, counting an entry as a predecessor. The message gives both logical indices, port identities and data. A slot checks the expected neighbors at its declared index, entry only at index one and termination exactly at \(S\). A physical read sends if and only if it is not counted as omitted. Its receiver checks its own address and the claimed value. We need two guarantees from each router. A used port must reach exactly one matching port with the same message. When constructing a trace we must realize arbitrary matchings after losing only \(O(f/L)\) ports to \(f\) forbidden bits.

\textbf{Route around completely lost switches.} For \(O(s)\) ports per side let \(N\) be the least power of four at least twice the larger port count. A group of capacity \(n\) has \(Cn\) switches per side, \(C\) a sufficiently large fixed square. Assign ports to distinct top switches on their respective sides. For \(n>4\) make four children of capacity \(n/4\). On each side join the parent switches to each child by a walk on \(Cn\) points followed by a fixed four-to-one projection. Use nonconstant norm \(\lambda<1/64\), orienting the input side downwards and output side upwards. At \(n=4\) connect both sides directly through four single middle switches. All degrees are bounded, even at the middle. There are \(O(s)\) switches per layer and \(O(s\log s)\) in all.

After \(b\) switch deletions work upwards. Lose a middle if deleted. Call a group dead if more than an eighth of either side is gone. Ignore dead children. For each surviving child delete parent switches with more than half their links to deleted child switches. If their respective fractions are \(x,y\), mixing gives

\[ x/2\le xy+\lambda\sqrt{xy}.\]

Hence newly deleted switches number at most \(4(\lambda/(3/8))^2<1/4\) times the child losses. All deletions sum to at most \(2b\). Maximal dead groups and lost middles cost \(O(b)\) leaf capacity. Discard deleted top ports, or all ports at this same cost if the root dies or fewer than \(N/2\) leaves survive.

Assign each request a distinct surviving leaf. At every branching on each side match the assigned parent switches into distinct live switches of their designated child. For a violating Hall subset of parent fraction \(0<x\le1/C\), the live neighbors have child fraction \(y<4x\). At least half its links go to these neighbors, so \(1/2\le y+\lambda\sqrt{y/x}<4/C+2\lambda\), impossible. Recurse on both sides. The direct middle links complete disjoint paths. Every path uses the same number of layers.

\textbf{Make partial damage cheap.} Each link, including an external link at either end, has \(h=\Theta(L)\) positions. These are the edges of another bipartite code as above with local rate \(3/4\), walk norm \(\lambda_1\le\tau/8\), \(\tau=1/16\), and degree divisible by four. Choose a square degree by repeating edges, and square side size, so \(h\) is square. Dimension is at least \(h/2\) and relative distance at least \((1/4-\lambda_1)/4\). Encode a message in its information coordinates, in order, padding as necessary. Use a sufficiently large fixed alphabet field. A position is blank (all bits zero) or active with a symbol, a choice of entering link at its tail and a choice of leaving link at its head. Omit the choice at an external end.

Fix \(\alpha=\tau/8\), \(0<\beta<10^{-6}\), and a separate symmetric walk \(R\) on the \(h\) positions of sufficiently small nonconstant norm \(\nu\). Impose the following tests at each switch.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Each active position must see at least \(1-\beta/4\) of its \(R\)-neighbors active on the chosen adjacent link with reciprocal choice. Test both directions.
\item
  Between different entering links forbid simultaneous activity along every \(R\) edge. Do the same between leaving links.
\item
  Each active leaving position reads the incident tuple at its code vertex on the chosen entering link. Output the corresponding symbol of the unique local polynomial word within fraction \(\tau\) of that tuple, counting blanks as errors. If none exists, output a fixed default. Alternate the vertex side by layer.
\end{enumerate}

These are constant-support truth tables on the arrays alone, including domain tests. There is no separately pinnable switch bit.

Call a link dense at active fraction \(1-\beta\) or above. Some fraction \(x\ge(1-\beta)/D'\) chooses the same neighbor, with \(D'\) the maximum number of choices. Its reciprocal active fraction \(y\) satisfies \(1-\beta/4\le y+\nu/\sqrt x\), hence \(y\ge1-\beta/2\). No two links going out of a switch can both have active fraction at least \(0.4\) by the second test and mixing. Each smaller alternative attracts at most \((\nu/(1-\beta/4-0.4))^2\) of the source positions. Choose \(\nu\) so these fractions sum to at most \(\beta\), also in reverse. Thus dense ports form disjoint complete paths. At most \(2\beta\) of a leaving link is blank or uses a wrong predecessor.

If the initial link differs from a codeword on at most \(\tau\alpha/4\) of the positions, at most \(\alpha/4\) of the first side\textquotesingle s vertices can decode incorrectly. Given a fraction \(x\le\alpha\) of bad vertices, the next bad fraction \(y\) satisfies

\[ \tau y\le xy+\lambda_1\sqrt{xy}+2\beta .\]

Indeed all errors are incident to bad vertices except blanks and wrong choices. For \(y\ge\alpha\), division by \(y\) gives a contradiction. The final discrepancy is at most \(\alpha+2\beta\). A codeword within \(\tau\alpha/4\) there must be the original one by distance. The bound is independent of path length.

\textbf{Fill a chosen path.} Take a positive endpoint tolerance \(\rho<\min(\beta/4,\tau\alpha/16)\). Initially blank at most \(\zeta h\) prescribed positions per link. Repeatedly blank a position with more than \(\beta/4\) of its neighbors blank on either adjacent path link. No fraction passes \(2\zeta\). At a first crossing, each adjacent link\textquotesingle s blanks could have caused at most \((\nu/(\beta/4-2\zeta))^2\) times their own count of deletions, by mixing and monotonicity. Choose \(\zeta<\beta/16\) and \(\nu\) so this factor is below \(1/4\).

Write true choices everywhere else. Put genuine code symbols on the first link and compute the prescribed rule on every later nonblank position \textbf{even if it gives the wrong answer}. Blanking a whole failed tuple could multiply losses at every layer. Instead use the preceding induction with \(\alpha'<\rho/4\) in place of \(\alpha\) and \(2\zeta\) in place of \(2\beta\). Taking \(2\zeta<\tau\alpha'/4\) gives final error below \(\rho/2\). Unused links are entirely blank.

\subsection{Making every used endpoint answer}\label{making-every-used-endpoint-answer}

Give each slot, read terminal or start terminal its own local verifier at scale \(\Theta(L)\). The verifier checks all of its ports and its predicate together.

\begin{itemize}
\tightlist
\item
  For each external array read activity and data at the fixed positions, guessing the entire vector with at most \(\rho h\) omitted reads. On a used port require agreement within \(\rho h\) of an active codeword. On an unused port require agreement within \(\rho h\) of blank. Hence used implies dense and dense excludes unused. Both endpoint errors are below \(\tau\alpha/4\). The preceding path argument identifies the messages.
\item
  Check the guessed codeword by local polynomial constraints. Gather its information digits in order by sorting on membership and index. The membership vector, and any other \(O(L)\) bits of fixed parameters, can be printed as constantly many fixed valid packets checked by the local packet test. Distance enforces their payloads. A primary or mask terminal checks its packet by that same test. A metadata terminal uses a printed value. For a primary symbol the guarded comparison reads all physical contributions directly, as in the spreading construction.
\item
  These tests have the local verifier\textquotesingle s size and indexing bounds. For sorting, pad to a power of two and recursively sort halves in opposite orders, merging by comparing opposite halves and recursively merging the two resulting halves. This is the \href{https://doi.org/10.1145/1468075.1468121}{bitonic network} with \(O(\log^2 L)\) layers of indexed comparisons. Incident code tuples use labeled walks. Each raw array position is one additional physical read with an omission counter as before. Thus the earlier proof with \(201f\) losses applies, using the smaller of the packet and raw omission allowances. In a chosen realization guess the actual endpoint arrays, with the path error already below \(\rho/2\).
\end{itemize}

How can a port force a check when no particular position need survive? At each owner attach all its external activity bits and any bare bins injectively to vertices of a constant-degree expander on \(\Theta(L)\) vertices. Place the local verifier\textquotesingle s candidate roots injectively on this same host. Each true attachment forces its vertex on. An on vertex must either turn on its own root or select an edge to an on vertex with strictly smaller nonnegative integer label. A vertex without a root must use the edge option. Off vertices cannot enable roots. Give labels \(O(\log L)\) bits and guard each oriented comparator separately by its edge selection, which forces both endpoints on. Unselected comparisons admit all-zero private wires. Descent forces a genuine root and thus the entire predicate. At a checked start require one entry on the chain. For a chosen realization a single active bin suffices. Extra entries in an arbitrary trace cannot weaken the requirement.

With \(g\le\epsilon L\) forbidden local bits, disable their vertices, both endpoints of damaged comparisons and vertices with lost checker roots. There are \(O(g)\) losses by the local verifier bound. The remaining graph has a component missing only \(O(g)\) vertices. Otherwise sum the expander cuts of components of size at most half against the deleted set, first to obtain a giant and then to bound its complement. For small enough \(\epsilon\) the giant contains a usable root. When needed turn on the giant and route by decreasing tree distance to that one root. Require attachments outside it to be zero, costing \(O(g)\) extra blanks or excluded bins. Otherwise the whole owner can be zero. Use the same construction on start terminals. The reverse trace chooses at most one true bare bin per bank.

Consequently every true bin forces a complete chain. Each dense message forces the opposite endpoint to be checked. Two chains cannot merge because each slot has only one incoming chain port. Disjoint ones would require \(2S\) slots. Conversely each checked slot leads back by decreasing index to an entry. Thus a single copy of each site is enforced and every unskipped physical read is authentic. This argument only needs the external arrays to persist across checks. The internal witnesses need not coexist.

\subsection{Charging the whole verifier}\label{charging-the-whole-verifier}

Choose \(D_0\) also so its quotients by the locator multiplicity \(D\) and the degree of \(H\) are integer squares. This is possible by repeating the check walk edges to make its degree \(D\) times a square divisible by 16, before choosing \(D_0\) and the field. Thus the number \(m=st/D\) of locator rows is square. Choose \(B\) as below, then \(m_0\) the largest square giving \(W=Bst\le\lambda k\). Packet sizes have bounded successive ratio so \(t=\Theta(L)\) is available, \(sL=\Theta(k/B)\) and \(W/k\to\lambda\). Thus \(p=\Omega(k)\).

Partition the \(mb_0\) bins into banks of \(\Theta(sL)\) bins each, padding the last with dummy bins forced off. Each bank has \(O(s)\) owners and a constant number of routers. It costs

\[ O(sL\log s)+O(sL\log^{O(1)}L)=O(sL\log k)\]

clauses, including activation and all endpoint checks. The number of banks is constant for fixed \(B,b_0\). The row triggers cost \(O(k)\). Support sizes are constant and the constructor runs in polynomial time by the packet, walk and elimination algorithms.

\textbf{Forward.} Keep the mask throughout. Hold the two primary blocks and visit each locator row with all its bins. Inspect each bank represented there separately, holding its bare bits and external arrays. Check one owner in full at a time and sweep each router by adjacent layers with every incident array present at each switch test. Thus witnesses combine to a simultaneous bank assignment. A failed locator row forces at least one successful check and therefore a legal edge. Unchanged mask and shared vertex packets have unique interpretations. Follow the rejected word as in consecutive edge bags, retaining common blocks. The extra peak is \(O(sL)+o(k)\) since one local check uses \(O(L\log^{O(1)}L)\) bits. The coefficient of \(sL\) is fixed before \(B,b_0\), since we expose a virtual symbol directly at its terminal and keep only one bank and a single row of bins. Choose \(B\) so the peak fits \((2+\epsilon_0)W\) with strict slack.

\textbf{Reverse.} Fix one good mask permanently and lift the projected trace of any shorter schedule. The data resets described above implement its vertex records. Between change sites keep each required bank assignment fixed. Charge a bank \(f\) held private bits from the two adjacent change sites together. Lose owners above \(\epsilon L\) local faults and switches incident to links above \(\zeta h/2\) forbidden positions. Take \(\epsilon\) small enough that light owners\textquotesingle{} attachment losses fit the other half of this allowance. The router pruning loses \(O(f/L)\) ports. Drop owners with any lost port, simply leaving their external links unused. No internal switch has to be deleted for this last step. In total \(O(f/L)\) owners are lost. This costs \(O(f)\) bins, including held bare bits and light owners\textquotesingle{} disabled attachments.

For \(f\le c sL\) with \(c\) small enough, surplus slots cover the losses and every class of lost physical terminals fits its own omission limit. Use a surviving bin, inject the logical sites into surviving slots and choose the true witnesses. Skip only lost physical reads. Route each matching separately, blanking every position touched by a forbidden bit and each unusable attachment. Local verifiers avoid their own forbidden bits. Everything disabled can be zero. A heavier bank loses all its bins, still \(O(f)\). The constants are independent of \(b_0\). Across banks at most \(2k\) bits are charged. Choose \(b_0\) so the \(b_0m/2\) choices from the two locator giants exceed all exclusions. Thus one row and bin survive at both boundaries. The assignment there agrees with zero on all held private bits, so even a lifetime crossing several changes is consistent. This proves the delay at cap \(k\) before reducing the width.

\subsection{Preserving the delay with only three literals}\label{preserving-the-delay-with-only-three-literals}

Let \(w_0\) be the fixed maximum clause width just obtained. A chain of partial disjunctions would expose intermediate answers. Instead the following square permits the trace to move a single error.

\textbf{Construction.} Leave clauses of length at most three unchanged for now. For a clause \(C\) of length \(a>3\), make a private square with \(2a\) rows and \(2a\) columns. Each row is a path with a vertex at each column. Each column is a separate path with a vertex at each row. At a crossing connect the two vertices by a two-edge path whose new midpoint is called a port. Label the ports in each row with all \(a\) literals, twice in order. Use one new bit per edge. There are fewer than \(16a^2\) bits.

Prescribe bit parities on the edges incident to each vertex, odd at one fixed path vertex and even elsewhere. Use one clause per violating local assignment. At a port append its label literal to each such clause. Thus the port equation is optional precisely when its literal is true. The maximum degree is three and the ports have degree two. Every parity clause includes \textbf{all} the incident edges. Call the resulting formula \(H\).

For any specified port we can satisfy every parity except there by putting ones along a path to it from the odd vertex. Satisfying all parities is impossible by summation modulo two. This proves the equivalence on full assignments. To transfer a schedule from the bounded-width formula, keep each original bag and in turn sweep the square of each replaced clause supported there. At row \(i\) add its horizontal edges, its port paths and the vertical edges incident to that row. This costs at most \(10a\) extra bits at once. Every edge then appears on a single interval of rows and every vertex is checked. Any trace would restrict to an original trace.

\textbf{The reverse transfer.} Given any schedule for \(H\), project each bag to its original variables and add the entire support of every replaced clause with at least \(a\) of its private bits in that bag. Call these times heavy for that clause and the remaining times light. Distinct additions have disjoint private budgets, so the projected bag is no larger. We show that every trace of the projected schedule lifts.

For one square, at a light time call a row clean if none of its path edges or its port paths is held. Call a column clean by the corresponding rule. Each held edge spoils at most one row and one column. Thus more than \(a\) rows and more than \(a\) columns are clean. In the graph of unheld edges all ports of clean rows belong to one component, since any clean column joins all those rows. \textbf{Any two light times have a common clean row}, hence have a common choice of port of each label in those components.

Place an extra empty bag at each end. Between successive light times all intervening bags are heavy. The projected trace holds the whole support of \(C\) there, with fixed values satisfying \(C\). Choose a port of a true literal in a row clean at both endpoints. If there is no intervening bag choose any port of a common clean row.

Start with a full edge assignment defective only at the first chosen port. Keep it through the intervening heavy bags. At a light time move the defect to the next chosen port by flipping a path of unheld edges between them. This preserves every edge bit in the light bag. Neither incident edge at the defective port is held there, so no clause at that port can be tested. Everywhere else parity alone suffices. At a heavy time the defect is excused by a true literal. The construction is offline and independent for each square. This proves the lift, including consecutive light times with no satisfying assignment required on the original clause.

Thus at cap \(v\) we lose no lower bound. The forward cost increases by at most \(10w_0\) names, so the strict linear slack still leaves at least 100 names below \(u\) for large \(u\). The square costs constant size per clause. No occurrence reduction is needed before the switch. This proves the delay lemma.

\subsection{Which clauses must the proof read again?}\label{which-clauses-must-the-proof-read-again}

Even a doubly exponential delay could be concentrated on one clause. Even many expensive clauses could be used in separate bursts, making a cache effective. We can exclude both explanations.

We will mark a fixed subset of the input clauses. At any slow budget every proof has at least \(R=4+3p(2^{2^p}-1)\) disjoint time intervals, each downloading \(\Omega(M)\) \textbf{different} marked clauses. The fast proof reads each marked clause just once.

In a schedule test only the clauses actually downloaded at each step. Keep the bags even when a substitution turns a test into a tautology. The forward direction of the schedule lemma still rules out a trace. We will count tests in this weaker model.

\textbf{One word step needs many rows.} Work first before the square conversion. For each word edge distinguish the pattern clauses forcing the OR of the bins on a failed locator row. There are \(m=\Theta(v)\) rows per edge and constantly many clauses per row. Project the bags to at most two records as before. For each edge take maximal intervals with both endpoints present. These intervals are disjoint, since there are only two record slots. Keep an interval if pattern clauses for \textbf{more than half} its rows are requested there.

There must be at least \(R\) kept intervals. Otherwise, one vertex bag per kept interval admits a trace by the shortest rejection bound. Extend its values over uninterrupted vertex lifetimes. If two retained bags use the same lifetime, all intervening retained bags contain that vertex. Give unused lifetimes arbitrary valid records.

On kept intervals use the original lift. On any other interval the two change sites allow more than \(m/2\) possible defect rows. Choose one whose pattern clauses were never requested there. Leave the bins and private verifier bits off. Only a pattern test at that row could fail. At change sites its full support is invisible. These choices can be made separately because each change moves the defect between any two rows of its allowed set. The packet resets and independent components for different word edges work as before. This gives the forbidden trace.

\textbf{One row needs many ports.} Replace each distinguished clause directly by a square with \(2a\) rows and \(2a\) columns, where \(a=w_0+\lceil\sqrt{\log_2 v}\rceil\). Repeat its labels cyclically so each row contains every literal. Leave the ordinary conversion unchanged elsewhere. The total size is still \(\Theta(v\log v)\). The extra \(10a\) names in a forward sweep fit in the strict linear slack for large \(v\).

For these larger squares call a bag heavy at \(h=\lfloor a/2\rfloor\) private bits, which eventually covers the original width. Project the whole support throughout a heavy interval. Request the original clause once there \textbf{only if} at least \(a^2\) distinct ports of that square had port clauses requested in that interval. Put that request at the first such download. Otherwise the light times on its two sides have at least \(a\) common clean rows, hence at least \(2a^2\) available ports. Put the defect at an unrequested one. No requested clause detects it. Where we do request the original clause, its support is constant, so a true label excuses the defect throughout. All light moves in the square proof remain legal.

\textbf{Who pays at the boundary?} In a kept record interval choose one projected request per counted row. A paying heavy interval might extend outside the record interval. But at either endpoint at most \(v/h\) distinct squares can be heavy. Discard those squares. At least \(m/2-2v/h=\Omega(v)\) distinct squares remain since \(h\) tends to infinity. Each has at least \(a^2\) distinct paying ports \textbf{inside} the record interval. Their clauses are distinct and the resulting bill is \(\Omega(v\log v)\) per interval.

\textbf{Pay for those ports once at the next budget.} Apply the switch to this ternary input. In the second projection the only requests for its clauses come from the corresponding selector disjunctions. Mark those disjunctions for port clauses of the enlarged squares, after splitting occurrences. Projection retains time order and these are distinct printed clauses. The spare 100 names cover the seven-name simulation after the forward square sweep has been budgeted.

Make one change before splitting occurrences. Include the test bit of each selector disjunction in the chain for \(a\) only. Keep its opposite-literal implications. The other main clauses still have tests in both chains. Neither projection changes. To delete a selector disjunction or one of its test implications, enable its test and take \(a=0,b=1\), with all main tracks false. Set all its selectors false for a missing disjunction. For a missing implication turn on just that selector and satisfy its one data literal if needed. Every other group can choose a slot guarded by \(a\). The other deletion witnesses work unchanged. Thus the occurrence splitting still preserves minimality.

The first chain sweep uses each selector disjunction once and the second skips it. These skipped tests have no switch or data occurrences, so the ordering of the long paths is unchanged. The forward track sweeps need no selectors. Each remaining bounded path serves constantly many local uses and each long path link is used constantly often in the sweeps. This proves the interval bound. If each interval sees at least \(\eta M\) marked clauses, at least \(\eta M/2\) of them must occur in at least \(\eta R/2\) intervals each, by counting incidences.

In particular, a cache holding \(\eta M/2\) input clauses must load at least \(\eta M/2\) more in each interval. This allows arbitrary initial contents and replacement, counting prefetches. The cache prices downloads only. It cannot supply extra working variables. The two proofs may still run different computations.

\section{The price of one extra head}\label{sec:6}

It remains to prove the control lemma. The forward proof may forget a parent just after producing its successor. Can a different proof avoid the one moment when both must be present?

\subsection{Instead of finding the missing track}\label{instead-of-finding-the-missing-track}

A direct scan that misses one partner can leave exactly the hole that pays for its updates. We will count \textbf{paths}, chosen after seeing the schedule. Across one test we can arrange \(q\) disjoint paths, each of which has to be represented at one of two times. The test itself puts two names on one path at the first time, so at least one path must use the other time. Crucially, that path takes up a slot throughout the remaining interval. Repeat the argument on a later range of the construction. The two sets of paths now use different names at the same final time. Two such charges rule out three suitably placed tests with comparable amounts of older work.

Two orders matter. The construction orders the names from positive sources to the denied output. A proof orders the bags in time. An edge in the construction only requires two lifetimes to meet at a test. It never forces their tests to be ordered in proof time.

To see the second order, give each uninterrupted lifetime of a name in a schedule a separate Boolean variable. The tested Horn clauses on these variables must be inconsistent in a traceless schedule. Mark the heads of tested facts and close under tested implications. If no denied head is marked, setting exactly the marked variables true would give a trace. From a marked denial recursively select one witness test and its marked parents for each required lifetime. Every test holds both parents and its head. On a physical track, following the same-track parents back gives a \textbf{history}. Its lifetimes form a connected interval since successive lifetimes overlap at a test. A history strictly inside an interval has every one of these lifetimes strictly inside it.

\subsection{How to certify a crowded interval}\label{how-to-certify-a-crowded-interval}

A black pebble can be placed with the parents present and removed freely. A white pebble can be placed freely and removed with the parents present. Change one pebble at a time. We use the Gilbert-Tarjan graph \(\Xi(i)\) of \href{https://people.csail.mit.edu/jakobn/research/PebblingSurveyTMP.pdf\#page=51}{Nordstrom, Definition 7.2 and Lemma 7.4} with \(4095m_*\) sources and as many sinks, where \(m_*=2^i\). The graph uses the explicit indegree-two linear-size superconcentrators of Corollary 5.17. A superconcentrator joins any two equally large subsets of inputs and outputs by vertex-disjoint paths, with the pairing left open.

The graph serves as a marker. Its crucial property is stronger than a peak space bound. With at most \(3m_*\) pebbles at each endpoint and at least \(80m_*\) distinct sinks visited, the cited lemma gives an entire interval with at least \(m_*\) pebbles throughout and at least \(180m_*\) distinct sources visited. We use a nonempty start.

Evaluate the graph once in construction order, keeping all outer sources, processing the first superconcentrator, two half-size calls in series and the last superconcentrator. Retain all sinks. Space satisfies \(P(N)\le P(N/2)+O(N)\) and size satisfies \(S(N)=2S(N/2)+O(N)\), for \(N=4095m_*\). Fix \(L\) large enough for this linear space including scratch tracks. Take the largest \(m_*=2^i\) with \(Lm_*\le q\). Choose \(\gamma>0\) so small that \(m_*>100\gamma q\) for all sufficiently large \(q\).

In the forward order use a free track for each newly live graph vertex. A free track still has a current Horn name. To introduce a source, refresh the free track by leading a meeting with another track and label its first head with that source. For a binary gate use the free track to lead meetings with its two parents in turn. Label the first head of the first meeting with the \textbf{first parent}, and the first head of the second with the gate. The second head of any meeting keeps its partner\textquotesingle s former label. A unary gate needs just one meeting. A track whose value is dead can be reused. These labels describe a projection, not extra variables. A source obligation can stop at its introduction. An alias follows its same-label predecessor back to introduction or to the gate test. At the binary gate test the two parent labels really are present. Only the first update overwrites unneeded data.

Keep every sink on its track. In the reading round every track leads a sequence of meetings with its specified neighbors. Both updates preserve the respective labels. Refreshes use a cyclic sequence touching every track and advancing the paths straight on their own tracks. No label is an extra Boolean variable.

\subsection{A routing section with no extra tracks}\label{a-routing-section-with-no-extra-tracks}

Use the same two-head meeting on current names \(x,y\), with new names \(z,w\) on their respective tracks. In the dependency graph we may continue two disjoint paths by \(x\to z\) and \(y\to w\). If only the first position is occupied, we may instead pass its path through \(x\to z\to w\) and leave the first position vacant. Vacancies here concern the selected paths alone. The formula and the forward proof never leave out a track.

For every pair of equally large sets we will connect the first set of inputs to the second set of outputs in \(O(q)\) fixed meetings. We never specify which path goes where. There is no reserve track.

First work with optional swaps on positions. A swap on occupied and empty positions is just a transfer. Schedule both directions, in succession. If both positions are occupied or both empty, take straight continuations. This realizes the required occupancy after every swap even when path identities change.

Partition the positions into a sufficiently large constant number of nearly equal blocks. For two blocks one can exchange occupancy on prescribed equal-sized subsets, one per block, fixing all other positions. Use the linear-size superconcentrator of \href{https://people.csail.mit.edu/jakobn/research/PebblingSurveyTMP.pdf\#page=46}{Corollary 5.17}, rounding its number of inputs up to the next supported size. Give each internal vertex its own position outside both blocks, including any padding. The constant number of blocks is chosen so all these positions fit. They may already be occupied.

Take disjoint paths from the first subset to the second. Print a switch for each edge except the last edges into the sinks, in topological order. Select the switches of the paths, moving the selected input positions to the predecessors of their sinks. Now switch along just the selected final edges and undo the first switches in reverse order. As a permutation this conjugates the middle swaps and hence swaps just the desired endpoint pairs. The printed list includes all options. The same argument exchanges disjoint subsets of one block by using separate input and output copies outside the block, connected by extra first and last edges. For arbitrary input and target sets pair the excesses and deficits, grouping by ordered block pair. Their number of groups is bounded. Only the sets matter within a group. This proves the claim.

Call this section a router. Write \(b=\lceil\log_2 q\rceil\) and \(\tau=\gamma^2/4\) with the small fixed \(\gamma\) of the outer marker. For \textbf{any} set \(A\) of at least \(\tau q\) tracks, a fixed starting section supplies \(q\) disjoint paths starting on \(A\), one at every output. Each batch uses one router to put as many vacancies as possible on \(A\), then starts new paths there. Start with all positions vacant. Each batch adds at least \(\tau q\) paths or finishes, so \(\lceil1/\tau\rceil\) batches suffice. Before every start refresh every track by a cyclic sweep of straight continuations. Thus a path moved off a position can never share its last name there with the new start. Add refreshes at both ends. The cost is \(O(q)\).

Reverse the list and interchange sender and receiver in each transfer meeting. Traversing \(w\to z\to x\) backwards now realizes the reversed transfer. This finishing section ends \(q\) paths on any specified set of at least \(\tau q\) tracks. Endpoints can occur at different construction times on the same track. A \textbf{collector} is the same finishing section for threshold \(q/2\), requiring only two batches.

\section{Forcing ordered tests in an unordered proof}\label{sec:7}

Fix a putative traceless schedule of cap \(q\) and mark lifetimes as above. The invariant for a prefix at level \(p\) is the following. In every closed interval \(I\) with at most \(p\) prefix names at each interior bag, fewer than \(\gamma q\) distinct tracks have a whole prefix history strictly inside. Start with the sources at \(p=0\). In each stage raise \(p\) by \(r=\min(\lfloor\gamma q\rfloor,q-p)\) until \(p=q\). For an interval at the new level cut at every interior bag holding more than \(p\) old prefix names. Each cut holds at most \(r\) names of this stage.

A stage has \(\lceil 2/\gamma\rceil\) blocks. Each is a buffer followed by one more band of exactly the same kind. Write \(m=m_*\) for the marker scale, so \(m>100\gamma q\). In every marker introduce all \(4095m\) sources first on distinct tracks. This fits the same linear sweep by choosing \(L\) sufficiently large before fixing \(\gamma\).

Use an undirected reading graph with edges between disjoint sets of size at least \(\gamma q/2000\). On the next square \(N\ge q\) power the locator walk to nonconstant norm below \(\gamma/5000\). With no edge between two such sets, mixing would give their geometric mean size at most \(N\gamma/5000\), impossible. Drop padding vertices, loops and repetitions. Add cyclic neighbors. This costs \(O(q)\) meetings since \(\gamma\) here is constant.

A buffer consists of \(C\) successive bands, for a sufficiently large constant \(C\). Each has, in construction order,

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  a finishing section for paths from earlier bands,
\item
  a starting section for paths to later bands,
\item
  a straight refresh, a copy of the outer marker, and a sparse reading round,
\item
  \(b+2\) panels as specified below, each costing \(O(q)\) meetings.
\end{enumerate}

The refresh puts both names of any tested update in the marker or its reading on the straight path through that part of the band. Tracks may be reused arbitrarily after their values die.

\subsection{What one band forces}\label{what-one-band-forces}

Consider a band and an interval \(B\) with at least \(\gamma q\) distinct tracks whose reading histories are strictly inside. Associate a name with the band containing its defining update. Assume at most \(m/10\) band names are held at the two endpoints of \(B\) together. The selected reading leaders touch all but at most \(\gamma q/1000\) sink tracks. Indeed any larger untouched set would contain a set of the required size disjoint from enough selected leaders, contradicting the reading graph property. Request these marked sink lifetimes at their reading tests inside \(B\).

Follow the marker projection back, stopping at lifetimes meeting either endpoint of \(B\). Freeze their labels as permanent pebbles. Trim every other selected lifetime to the interval spanned by its witness test and its selected uses, including the requested reading tests. Keep the tests in their actual order. Merge overlapping lifetimes of the same graph label. Every resulting nonpermanent appearance contains a graph test, since following alias links preserves the label and decreases construction order. Place white at entry. At a graph test remove white and then place black with the parents still present. Erase black at exit. Open arrivals before tests and close departures afterwards. This gives a conditional black-white pebbling. Each intermediate configuration fits into its actual test bag plus the permanent labels. If there are no permanent labels, start at the first singleton to meet the nonempty-start convention.

Use the \textbf{second conclusion} of \href{https://people.csail.mit.edu/jakobn/research/PebblingSurveyTMP.pdf\#page=53}{Nordstrom, Lemma 7.4}. The two endpoint loads are at most \(m/10\) and more than \(80m\) sinks are visited. There is an entire interval of configurations of load at least \(m\) during which at least \(180m\) distinct sources appear. Call this the high interval. Each configuration in it uses at least \(9m/10\) distinct marked names of this band\textquotesingle s marker or reading, after subtracting all permanent labels. Record one test time from the high interval as the peak. Its test uses two successive names of one track.

At the peak at least \(9m/10\) tracks have \textbf{no} held name from before the marker, counting the starting section as before it. Indeed at most \(q-9m/10\) older names fit. The many new names might all sit on very few tracks. The source visits will give us many distinct tracks when we need them.

\textbf{Local consequence.} Let \(t,t'\) bracket the peak within \(B\), with fewer than \(m/10\) band names there in total. Then at least \(m\) distinct tracks have marked source introductions strictly between them.

Indeed the whole high interval stays between those two times. To see this even across skipped bags, keep a separate appearance whenever the union of selected lifetimes for a label disconnects. Close departures at the earlier test and open arrivals at the later one. The configuration carried across any gap within the high interval has load at least \(m\). At least \(9m/10\) of its labels require band names throughout the gap. Thus the interval cannot cross either cheap endpoint.

Discard permanent sources. For each remaining source visited in the high interval, follow the alias links to its actual introduction, even for a source that was guessed and checked later. This stays within a connected appearance. If the appearance reaches \(t\) or \(t'\), charge a name there. Distinct source labels charge distinct names. After losing at most \(m/10\) permanent sources and \(m/10\) more at these endpoints, at least \(m\) of the \(180m\) introductions remain. They use distinct tracks by design.

\subsection{Three peaks with comparable amounts of older work}\label{three-peaks-with-comparable-amounts-of-older-work}

We now prove the buffer bound. In an interval \(B\) without an interior cut, suppose at least \(\gamma q\) tracks have whole buffer histories strictly inside. Fix one per such track. Except on fewer than \(\gamma q\) tracks, every marked stage lifetime meeting \(B\) connects along its own history to an endpoint of \(B\). Indeed otherwise its whole old prefix history lies strictly inside, contrary to the preceding invariant once the exceptional tracks are excluded. We assume no fixed set of missing tracks.

Apply the band argument to these histories, discarding bands with more than \(m/10\) names at the endpoints. This loses at most \(20q/m\) bands by disjointness. At most \(O(q/m)=O(1)\) recorded peaks coincide since distinct bands have disjoint names. Keep one at each time.

For a retained peak \(t\) of band \(i\) let \(c(t)\) be the number of physical names held there that are strictly older than \textbf{band} \(i\), so even the finishing section of \(i\) is excluded. Group peaks by the integer \(d\) such that

\[ 2^d\le c(t)+1<2^{d+1}.\]

If one group has sufficiently many peaks, the next argument gives a contradiction. It will suffice to use it only when \(c(t)\) is at least a fixed positive fraction of \(q\). In construction order extract a subsequence of that group with strictly monotone times of length \(n\), a sufficiently large constant depending only on \(\gamma\). Indeed the lengths of the longest increasing and decreasing subsequences ending at each entry give distinct pairs, so \(n^2\) entries suffice. Reverse the time axis if necessary. We use just interval containment and overlap from now on.

At each selected peak take the tracks with no name older than the marker there, excluding the exceptional tracks of \(B\). Each set has size at least \(\gamma q\). Some peak \(H\) has at least \(\gamma^2 n/8\) earlier peaks whose sets intersect its own in at least \(\gamma^2 q/4\) tracks each. To see this, sum \(\binom{d_x}{2}\) over tracks, with \(d_x\) the number of sets containing that track. Cauchy-Schwarz and \(\sum d_x\ge n\gamma q\) give at least \(\gamma^2 n^2 q/3\) for large \(n\). Smaller intersections account for at most \(\gamma^2 n^2 q/8\). Each other pair contributes at most \(q\). Group the remaining pairs by their later peak.

Keep two such earlier peaks \(t_1<t_2<H\) leaving at least \(\lceil 1/\gamma\rceil\) intervening peaks of the monotone subsequence in each gap. Indeed each spacing requirement excludes at most a constant number of candidates, whereas \(\gamma^2 n/8\) can exceed twice that constant plus two. Write \(i_1,i_2,i_3\) for the bands of \(t_1,t_2,H\) respectively. The intervening peaks need not share any missing tracks with \(H\).

\subsection{Forcing an extra occupied name}\label{forcing-an-extra-occupied-name}

Apply the following argument to each successive pair \((t,t')\) in \((t_1,t_2,H)\). Write \(i\) for the band of \(t\). Let \(A\) be the common set just obtained for \(t,H\). No marked name of a track in \(A\) from the starting section of band \(i\) can occur anywhere in \([t,H]\). Otherwise follow its physical track history to an endpoint of \(B\). It must cross \(t\) or \(H\) on that track using only names older than both markers. This contradicts the choice of \(A\).

Choose an intervening peak whose band \(j\) contributes at most \(2\gamma q<m/10\) names at \(t,t'\) together. This is possible by disjointness. The local consequence gives \(m\) source introductions strictly between \(t\) and \(t'\). Drop any track with a band-\(j\) name at \(t\) or \(t'\), losing at most \(m/10\) tracks. This leaves at least \(\tau q\) tracks, called \(B'\).

On each, follow the marked source name back along its physical track through \textbf{all} of the finishing section of band \(j\). These lifetimes lie strictly inside \((t,t')\). A first exit would put a band-\(j\) name at one of its endpoints. Thus we have marked demands for every possible path end on \(B'\) there. This is why we did not simply route many paths to one final name.

Since \(|A|\ge\gamma^2 q/4=\tau q\), we can use the starting section of \(i\) with \(A\), continue straight on every track through the chosen test at \(t\) and every intervening meeting, and use the finishing section of \(j\) with \(B'\). The result is \(q\) vertex-disjoint paths of physical names. Each edge is a genuine parent-to-head edge. Ignore the other parent when following a path backwards from its marked demand.

The \(c(t)\) older names held at \(t\) lie on none of these paths. The actual test at \(t\) holds two different names on \textbf{one} straight path. Consequently at most \(q-c(t)-1\) paths have any physical name at \(t\). This counts every held name, even if its lifetime differs from the one used below. For each remaining path follow the demand backwards along the chosen witnesses. Consecutive lifetimes overlap. Their union contains a time in \((t,t')\) and must leave \([t,H]\) since its starting name is forbidden there. It cannot cross \(t\), so it covers all of \([t',H]\).

Thus at \(H\) at least \(c(t)+1\) names are held from bands starting at \(i\) and ending \textbf{strictly before} the band of \(t'\). The two applications charge disjoint ranges of bands, \([i_1,i_2)\) and \([i_2,i_3)\). Both ranges are older than band \(i_3\). Therefore

\[ c(H)\ge (c(t_1)+1)+(c(t_2)+1)\ge 2^{d+1},\]

contrary to the group containing all three peaks. Only the new charges must persist. The old names counted at \(t_1\) and \(t_2\) need not survive even one step.

\subsection{An interval with almost no room to reorder}\label{an-interval-with-almost-no-room-to-reorder}

Here is how to use only a constant number of large bands. After each buffer reading put the promised panels. Each has a router, a straight refresh, a second straight refresh, another router and a collector. Insert extra straight refreshes between sections so that paths cross every boundary at distinct current names, with those boundary names assigned to the preceding section. For a track\textquotesingle s central event use the test introducing its new name in the second refresh. Its previous name was already refreshed within this panel.

Fix \(\delta>0\) sufficiently small that \(D=\lfloor\delta q\rfloor\) is less than \(m/100\) and \(q/1000\). The preceding three-peak proof already excludes sufficiently many peaks with \(c(t)>D\): only a constant number of dyadic groups meet that range. Thus with a sufficiently large \textbf{constant} number of bands we can instead select four peaks \(t<R<J<H\) in increasing band order with \(c\le D\) at all four. Use the same monotone subsequence argument, reverse time if necessary, and leave enough peaks between \(R,H\) to choose \(J\) cheap at both ends as above. Here \(J\) denotes the test time as well as identifying its band.

Use the panels immediately after the marker and reading of \(t\). At \(t\) at least \(9m/10\) tracks have no name older than the marker. Remove the exceptional tracks and those with names older than this marker at \(H\), losing fewer than \(\gamma q+D\). As before this supplies at least \(\tau q\) tracks whose starting names are forbidden throughout \([t,H]\). Use the finishing section at \(J\) to supply \(q\) demands strictly between \(R,H\). We have \(q\) disjoint paths from forbidden starts to demands, straight throughout the panels.

Follow each demand back along its path by actual witnesses. At most \(D\) of these paths touch \(H\), since their names are strictly older than its band. On each remaining path the start is before \(t\) and the demand after \(R\). Its chain of overlapping lifetimes crosses every bag from \(t\) to \(R\), and even every gap between consecutive bags there. It is immaterial whether the tests along the chain occur in order. We can discard paths touching \(H\) for this observation. We retain \textbf{all} \(q\) paths as construction options for the next argument.

\subsection{A cut cannot spread across a router}\label{a-cut-cannot-spread-across-a-router}

At a time \(u\) between \(t\) and \(R\), consider either router of any panel. Write \(a,b',z\) for the numbers of held physical names before, inside and after it in construction order. Classify names by defining updates, putting sources first. Charge the last name produced on each track by the router only to the router. The right suffix begins immediately after that name. Then

\[ \min(a,z)\le D.\]

Indeed remove the names held at \(u\) and at \(H\) from the path system. At least \(q-a-D\) disjoint input paths to the router survive on the left and at least \(q-z-D\) output paths survive on the right. For precision divide the at most \(D\) relevant names at \(H\) (anywhere from the starting section through the chosen finishing section) into counts \(d_1,d_2,d_3\) in the same three ranges. If \(a,z>D\), both \(q-a-d_1\) and \(q-z-d_3\) exceed \(b'+d_2\), since \(a+b'+z\le q\). Route \(b'+d_2+1\) of the surviving inputs to as many surviving outputs. Some path avoids all removed names. Its demand lies in \((u,H)\), and following the new path backwards must encounter a forbidden start or cross one of the two endpoints. Both are impossible. Here we can leave a physical track. Both parents at the selected test are marked, so either edge can continue the backward path.

At \(t\) there are more than \(D\) names before the first router, so at most \(D\) after it. At \(R\) there are at most \(D\) names before the end of the panels by the choice of \(R\). To put a central test away from both boundaries, discard the first panel and use the remaining \(b+1\) panels. At each endpoint all but at most \(D\) of the crossing chains have just one physical name there: at least \(q-D\) chains are present. Consequently at least \(q-5D\) chains avoid \(H\), have just one name at each endpoint, with the one at \(t\) earlier than all retained panels and the one at \(R\) later. For each such chain the whole retained part lies strictly between \(t,R\). An excursion outside would give a second name at an endpoint.

\subsection{Finding the ordered tests}\label{finding-the-ordered-tests}

In each retained panel \(i\) take a median \(u_i\) of the central test times on these chains. At least \((q-5D)/2\) chains have a name at \(u_i\) after its first router: follow their earlier central tests forward to \(R\). At least as many have a name there before the second router, following later central tests back to \(t\). The cut bound on the two routers gives

\[  \begin{aligned}
  a_i&=\#\{\text{held names before panel }i\text{ at }u_i\}\le D,\\
  &\phantom{={}}\#\{\text{held names after its second router at }u_i\}\le D .
  \end{aligned}\]

The test at \(u_i\) holds two names on one straight track between the routers.

These times strictly increase. At any \(u_i\), except on at most \(3D\) of the chosen chains, there is a unique held name on the chain and it lies in this panel no later than the end of its second router. Call such a chain good at that time. For a pair of panels choose a chain good at both. Equal times would demand different unique names. An inversion would force the chain from \(t\) to the earlier panel to cross the later panel\textquotesingle s time before reaching that later name in construction order, another contradiction.

Between \(u_i\) and \(u_{i+1}\) at least \(q-11D\) tracks therefore have their entire collector histories of \(i\) strictly inside in proof time. Use the same chains good at both times. The collector comes after the first unique contact and before the second. A contact at either boundary would violate uniqueness. The collector thus supplies \(q\) demands there by routing backwards \textbf{inside} the collector. Use straight paths from the forbidden starts through to the collector entrance.

\subsection{Doubling from a single duplicate}\label{doubling-from-a-single-duplicate}

Fix \(j>i\). At \(u_j\) count \(e_i\) names from panel \(i\). We claim \(e_i\ge a_i+1\). Use the original forbidden starts and the demands in \((u_i,u_{i+1})\), now avoiding the two bags at \(u_i,u_j\). Split at the first router of \(i\). Let \(b_i\) names at \(u_i\) be in that router and \(z_i\) after it. Among the \(e_i\) let \(e'\) be inside that router. On the left there are at least \(q-a_i-D\) survivors since \(a_j\le D\). This exceeds \(b_i+e'\): at least \((q-5D)/2\) names at \(u_i\) are after the router and \(e'\le D\). On the right the central duplicate hits a single path. There are at least

\[ q-z_i+1-(e_i-e')\ \ge\ a_i+b_i+1-e_i+e'\]

survivors. Here only names through the collector of \(i\) can hit a right path. If \(e_i\le a_i\), both sides exceed \(b_i+e'\). Route as before to get a path avoiding both bags, impossible.

All these charges are disjoint at the same \(u_j\). Thus \(a_j\ge\sum_{i<j}(a_i+1)\), so \(a_j+1\ge2^{j-1}\) indexing the retained panels from one. At \(j=b+1\) this exceeds \(D+1\). This proves the buffer bound. Large markers bought the two outer boundaries. The cheap panels supply every doubling inside.

\subsection{Why the same argument advances the invariant}\label{why-the-same-argument-advances-the-invariant}

Suppose \(\gamma q\) or more distinct tracks have whole new prefix histories strictly inside \(I\). Some block contributes at most \(\gamma q\) names at the two ends of \(I\) together, since all blocks together contribute at most \(2q\). Apply the band argument to its last band in \(I\). Its peak cannot be a cut because at least \(9m/10>r\) stage names occur there. Bracket it by the nearest cuts, using the ends of \(I\) if necessary. At the two brackets together there are at most \(2\gamma q<m/10\) names from the \textbf{whole block}.

The local consequence puts at least \(m\) distinct source introductions strictly between these brackets. Follow their physical tracks back through the preceding buffer. An escape costs a block name at a bracket, leaving at least \(m-2\gamma q>\gamma q\) whole buffer histories between consecutive brackets. This contradicts the buffer bound and proves the invariant. No rearrangement of the given schedule was required.

\subsection{Returning to the original input}\label{returning-to-the-original-input}

At \(p=q\) append a leader scan over all other tracks and deny the last head \(w\) of the last meeting. Its marked lifetime requires the last leader head \(z\), forcing a full prefix history on each track. With empty bags at the two ends this contradicts the invariant. Thus the price exceeds \(q\), and the unit sweep gives equality at \(q+1\).

All routing choices were made on a fixed graph for the lower bound. The printed meetings, not those choices, pay for the forward proof. With these parameters the controls cost \(O(q b)\) meetings. There are constantly many stages, blocks and bands per buffer. Each band uses \(O(qb)\) meetings for its marker while its reading and end sections cost \(O(q)\) each. It has \(O(b)\) panels at \(O(q)\) apiece. All lists are polynomial-time constructible.

The reverse size bound needs no general pebbling theorem. In even one band, each of its \(b+2\) panels refreshes all \(q\) tracks with fresh names. The main computation retains every rule. This proves the control lemma and completes the proof of the two thresholds.

\subsection{The graph also has an exact pebbling price}\label{the-graph-also-has-an-exact-pebbling-price}

Keep just the ancestors of the denied output. With one vertex changed per move, the minimum peak in a black-white pebbling from empty to empty visiting that output equals the one-shot black price, exactly \(q+1\). Indeed take a bag per configuration. Every pebble lifetime has a justification, at placement for black and at removal for white. The parents are present with the child at that test. A trace would therefore give every occupied name value one by induction on graph order, contradicting the denial at the visit. This argument includes a white visit. The forward sweep places every needed vertex just once and erases it after its last use. The graph has indegree at most two and outdegree at most three. Its \(O(q\log q)\) vertices are optimal in order by the bounded-indegree black pebbling upper bound (Nordstrom, Theorem 6.1). The convention here excludes sliding a pebble in place of a separate placement and removal.

\subsection{What remains open}\label{what-remains-open}

The fast proof reads every clause but uses the slow clauses in local tests. It never finishes the counter faster. Can one keep minimality, width three and three occurrences and use only \(O(k)\) total steps at \(k+1\)? Our control already costs order \(k\log k\) by its printed refreshes. This is a limitation of the construction alone.